\documentclass[11pt,a4paper]{article}
\usepackage[left=27.5mm,right=27.5mm,top=24mm,bottom=23mm]{geometry}
\usepackage{iftex}
\usepackage{amsmath,amsthm,booktabs}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{amssymb}
\else
  \usepackage{fontspec}
  \usepackage{unicode-math}
  \IfFontExistsTF{Times New Roman}{\setmainfont{Times New Roman}}{}
  \IfFontExistsTF{Menlo}{\setmonofont{Menlo}}{}
  \IfFontExistsTF{STIX Two Math}{\setmathfont{STIX Two Math}}{}
\fi
\usepackage[hidelinks,unicode]{hyperref}
\ifdefined\reviewcopy
\else
  \AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
    \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}}
\fi
\hypersetup{pdftitle={The left endpoint of Revesz's cosine coefficient domain},
  pdfauthor={Mingon Kim},pdfsubject={Fourier analysis}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\newcommand{\dm}{\,dm}
\begin{document}
\begin{center}
{\LARGE\bfseries The left endpoint of R\'ev\'esz's cosine coefficient domain\par}
\medskip
{\large Mingon Kim}\par
Independent researcher, Busan, Republic of Korea\par
\href{mailto:nut40000000@gmail.com}{\texttt{nut40000000@gmail.com}}
\quad \href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}
\end{center}

\begin{abstract}
For a nonnegative continuous even function on the circle with mean one and
nonnegative cosine coefficients of orders two and above, how negative can
the first coefficient be? R\'ev\'esz left open whether its lower endpoint
$A$ belongs to the feasible domain. We prove that the domain is $(A,2)$.
The proof uses a perturbation supported where the function is positive,
with zero mean, strictly negative first coefficient and nonnegative higher
coefficients. For polynomials of degree at most eight, the minimum is
$-1-1/\sqrt5$. A two-point inequality and an explicit polynomial give
matching certificates. Finally, a finite linear program gives upper and
lower bounds for $A$ whose difference is $O(n^{-2})$. At $2\,047$ grid
points the certified interval is $[-1.4832005976,-1.4831865000]$.
\end{abstract}
\noindent\textit{Mathematics Subject Classification (2010 and 2020).}
Primary 42A05. Secondary 42A82.
\textit{Running head.} The left cosine coefficient endpoint.

\section{The coefficient domain}
On the circle $\T=\R/(2\pi\Z)$ use normalized Haar measure $dm(x)=dx/(2\pi)$.
The Fourier coefficients are $\widehat f(k)=\int_{\T}f(x)e^{-ikx}\dm(x)$. For $a\in\R$ let
$\F(a)$ consist of the real continuous even functions $f$ on $\T$ with
\begin{equation}\label{eq:class}
 f(x)\ge0,\qquad \widehat f(0)=1,\qquad 2\widehat f(1)=a,\qquad
 b_k:=2\widehat f(k)\ge0\quad(k\ge2).
\end{equation}
Put $D=\{a:\F(a)\ne\varnothing\}$ and $A=\inf D$. For $a\in D$ define
$\alpha(a)=\inf_{f\in\F(a)}f(0)$. Let $A_n$ denote the least first
coefficient in the subclass of degree at most $n$. This minimum exists
because each coefficient has absolute value at most two and the feasible
coefficient set in finite dimensions is closed and nonempty.

R\'ev\'esz proved that $D$ is either $(A,2)$ or $[A,2)$ and that
$-\sqrt3\le A\le-\sqrt2$ \cite[Prop.~4.1]{revesz95}. The domain is the
subject of Problem~22 in the 2007 Paris problem collection \cite{paris}.
Question~4 of \cite[p.~158]{revesz07} also asks for the endpoints $A_n$.
The fixed-parameter problem of whether a finite polynomial minimizes
$f(0)$ for prescribed $a\in D$ is addressed in \cite{kim}. Here the first
coefficient itself is the quantity being minimized.

\begin{theorem}\label{th:domain}
The feasible domain is $D=(A,2)$, and $\alpha(a)\to+\infty$ as $a\downarrow A$.
\end{theorem}

\begin{theorem}\label{th:degree}
We have $A_1=-1$, $A_2=\cdots=A_6=-\sqrt2$, and $A_8=-1-1/\sqrt5$.
\end{theorem}

Section~\ref{sec:grid} gives certified bounds for $A$ at arbitrary precision.
Finding a closed form for $A$ and determining $A_n$ in every degree remain open.

\section{Nonattainment at the left endpoint}
In \eqref{eq:class} the series
\begin{equation}\label{eq:series}
 f(x)=1+a\cos x+\sum_{k\ge2}b_k\cos(kx)
\end{equation}
converges absolutely and uniformly. Indeed, the Fej\'er means at zero
converge to $f(0)$. The weights $(1-k/(N+1))_+$ on the nonnegative tail
increase to one. Thus $\sum_{k\ge2}b_k=f(0)-1-a<\infty$, and uniqueness
of Fourier coefficients gives \eqref{eq:series}.

\begin{lemma}\label{lm:origin}
If $a<-4/3$ and $f\in\F(a)$, then $f(0)>0$.
\end{lemma}
\begin{proof}
This follows from \cite[Prop.~4.4(v)]{revesz95}. For a direct proof
write $s=-a$. If $f(0)=0$, then $\sum b_k=s-1$. Subtracting $f(0)$ in
\eqref{eq:series} gives $\sum b_k(1-\cos(kx))\le s(1-\cos x)$. For
$0<|x|<\pi$, divide by $1-\cos x$ and keep any finite initial segment
of the nonnegative sum. Let $x\to0$ and then increase the length of the
segment. This gives $4(s-1)\le\sum k^2 b_k\le s$, contradicting $s>4/3$.
\end{proof}

\begin{lemma}\label{lm:local}
For each open arc $U$ about zero there is a real even smooth function $h$
supported in $U$ such that $\widehat h(0)=0$, $\widehat h(1)<0$, and
$\widehat h(k)\ge0$ for $|k|\ge2$.
\end{lemma}
\begin{proof}
Choose a symmetric arc $V$ with $\overline V-\overline V\subset U$
and $\cos x>0$ on $V$. Take a nonzero real even smooth function
$\psi\ge0$ supported in $V$. Set $\widetilde\psi(x)=\psi(-x)$,
$\phi=\psi*\widetilde\psi$ and $L=-d^2/dx^2$. The function
$h=L(L-2)\phi$ is supported in $U$, since differentiation preserves
support. Its Fourier coefficients are
\[
 \widehat h(k)=k^2(k^2-2)|\widehat\psi(k)|^2.
\]
The multiplier vanishes at zero and is positive for $|k|\ge2$.
At $k=1$ it is $-1$, and $\widehat\psi(1)=\int\psi(x)\cos x\dm(x)>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:domain}]
For $a<-4/3$ in $D$, choose $f\in\F(a)$. Lemma~\ref{lm:origin} supplies
an arc $U$ about zero on which $f\ge m_0>0$. Take $h$ from
Lemma~\ref{lm:local}. If $0<\varepsilon<m_0/(1+\|h\|_\infty)$, then
$f+\varepsilon h$ is positive on $U$ and equals $f$ off $U$. It has mean
one and nonnegative higher coefficients. Its first coefficient is
$a+2\varepsilon\widehat h(1)<a$.

The polynomial
\begin{equation}\label{eq:square}
 q(x)=1-\sqrt2\cos x+\tfrac12\cos(2x)=(\cos x-1/\sqrt2)^2
\end{equation}
gives $A\le-\sqrt2<-4/3$. Existence at $A$ would therefore produce
a feasible coefficient below $A$. Convex combinations show that $D$
is an interval. Every member of the class has $a=2\int f(x)\cos x\dm(x)<2$,
since $f$ is a continuous probability density. The normalized Fej\'er
kernels have first cosine coefficients $2N/(N+1)$ and nonnegative
higher coefficients. Hence $\sup D=2$.

The assertion about $\alpha$ now follows from \cite[Prop.~4.2(ii)]{revesz95}.
For completeness, if some sequence $a_j\downarrow A$ had bounded
$\alpha(a_j)$, choose $f_j\in\F(a_j)$ with $f_j(0)\le\alpha(a_j)+1$.
Then $\sum_{k\ge2} b_{j,k}=f_j(0)-1-a_j$ is bounded. Pass to a subsequence
on which $f_j\,dm$ converges weakly to a probability measure $\mu$.
The coefficients $b_{j,k}$ converge to $b_k=2\widehat\mu(k)\ge0$ for
$k\ge2$, with $\sum b_k<\infty$ by Fatou's lemma. By uniqueness of
Fourier coefficients of measures, $\mu$ has continuous density
$1+A\cos x+\sum b_k\cos(kx)$. This density is everywhere nonnegative,
which would put $A$ in $D$.
\end{proof}

\section{A sharp bound in degree eight}
\begin{proof}[Proof of Theorem~\ref{th:degree}]
In degree one, $1+a\cos x\ge0$ if and only if $|a|\le1$.
For degrees two through six, evaluation at $\pi/4$ gives
$0\le f(\pi/4)\le1+a/\sqrt2$, because $\cos(k\pi/4)\le0$ for
$2\le k\le6$. Equality is attained by \eqref{eq:square}.

For degree eight write $r=\sqrt5$, $w=2r/5$, $v=1-r/5$ and
$m_k=w\cos(k\pi/5)+v\cos(k\pi/3)$. The cosine addition formula gives
\[
\begin{array}{c|rrrrrrrrr}
 k&0&1&2&3&4&5&6&7&8\\ \hline
 m_k&1+\frac r5&1&0&-\frac32+\frac{3r}{10}&-1&
        \frac12-\frac r2&\frac12-\frac{3r}{10}&0&0 .
\end{array}
\]
In particular $m_k\le0$ for $2\le k\le8$. Since $w,v>0$,
\[
 0\le wf(\pi/5)+vf(\pi/3)
 =1+r/5+a+\sum_{k=2}^{8}b_km_k\le 1+r/5+a.
\]
For equality it suffices to use the frequencies $1,2,7,8$, since the
moments at $2,7,8$ vanish. Requiring double zeros in $t=\cos x$ at
$c=\cos(\pi/5)=(1+r)/4$ and $1/2=\cos(\pi/3)$ gives the candidate
\[
 a=-1-r/5,\qquad b_2=(5+3r)/20,\qquad
 b_7=-11/30+9r/50,\qquad b_8=23/60-17r/100 .
\]
Take all other $b_k=0$. These three higher coefficients are positive.
To check the sign of the whole polynomial, put $u=(1+t)/2$. With the
displayed coefficients the exact factorization is
\[
 f(x)=\frac{(t-c)^2(t-1/2)^2}{75}
       \sum_{i=0}^{4}\binom4i d_i u^i(1-u)^{4-i},
\]
where
\begin{align*}
 (d_0,d_1,d_2)&=(120-40r,\,-1160+544r,\,8760-3896r),\\
 (d_3,d_4)&=(-200+208r,\,760+312r).
\end{align*}
The identity follows by expanding $T_k(\cos x)=\cos(kx)$ with
$T_0=1$, $T_1=t$, $T_{k+2}=2tT_{k+1}-T_k$ and reducing $r^2=5$.
The rational bounds $2236/1000<r<2237/1000$ give $d_i>0$ for every
$i$. The Bernstein basis functions in the sum are nonnegative on
$0\le u\le1$. Thus $f\ge0$ and its first coefficient attains the lower bound.
\end{proof}

\section{A two-sided finite computation}\label{sec:grid}
Fix $n\ge2$ and put $m=2n+1$, $x_j=2\pi j/m$, $C_{kj}=\cos(kx_j)$.
For an even probability measure on the grid, write $p_0$ for the mass
at zero and $p_j$ for the total mass at $\pm x_j$ when $1\le j\le n$.
On the simplex $p_j\ge0$, $\sum_{j=0}^{n}p_j=1$, define
\begin{equation}\label{eq:lp}
 B_m=\min_p\left\{2\sum_{j=0}^{n}p_j C_{1j}\ \middle|\
             \sum_{j=0}^{n}p_j C_{kj}\ge0\quad(2\le k\le n)\right\}.
\end{equation}
The feasible set is compact and contains the unit mass at zero.

\begin{theorem}\label{th:grid}
Let $\rho=\cos(\pi/(n+2))$. Then
\[
 B_m/\rho\le A<\rho B_m,\qquad 0<A_n-A\le |A|(1-\rho).
\]
The first interval has width at most $2(\rho^{-1}-\rho)=O(n^{-2})$.
\end{theorem}
\begin{proof}
Use the coefficient extremizer of Fej\'er \cite{fejer}, in the following
normalization. Let $\theta=\pi/(n+2)$, $v_j=\sin((j+1)\theta)$ for
$0\le j\le n$, and
\[
 K_n(x)=\frac{\left|\sum_{j=0}^{n}v_j e^{ijx}\right|^2}
                  {\sum_{j=0}^{n}v_j^2}.
\]
This nonnegative polynomial has mean one. All its coefficients are
nonnegative by the autocorrelation formula. With $v_{-1}=v_{n+1}=0$,
multiply $v_{j-1}+v_{j+1}=2\rho v_j$ by $v_j$ and sum to obtain
$\widehat K_n(1)=\rho$.

If $f\in\F(a)$, then $g=f*K_n$ is a feasible polynomial of degree at most
$n$ with first coefficient $\rho a$. Put mass $g(x_j)/m$ at each of the
$m$ grid points. The grid average of $e^{i(\ell-k)x}$ is zero unless
$\ell-k$ is divisible by $m$. For $|k|,|\ell|\le n$, this occurs only
when $k=\ell$. The resulting grid measure and $g\,dm$ therefore have
equal Fourier coefficients at every $|k|\le n$, including zero. It
follows that $B_m\le\rho a$ and $A_n\le\rho a$. Let $a\downarrow A$.

In the reverse direction, convolve a minimizing grid measure in
\eqref{eq:lp} with $K_n$. This produces a feasible polynomial with
first coefficient $\rho B_m$, so $A\le A_n\le \rho B_m$. Theorem~\ref{th:domain}
and finite-dimensional attainment give $A<A_n$. Combining both directions
gives the two bounds. Since $B_m\le\rho A<0$ and $|B_m|\le2$, the interval
width is $|B_m|(\rho^{-1}-\rho)$.
\end{proof}

\subsection*{Rational certificates}
To certify \eqref{eq:lp}, enclose $C_{kj}$ in rational intervals
$[l_{kj},u_{kj}]$. For any nonnegative rational multipliers $y_k$,
\[
 \lambda=\min_{0\le j\le n}\left(2l_{1j}-\sum_{k=2}^n y_k u_{kj}\right)
 \ \le\ B_m.
\]
Indeed, averaging the expression without interval rounding against any
feasible $p$ subtracts a sum of nonnegative moments from the objective.
For the opposite bound start with nonnegative integer weights $w_j$ of
positive total mass, and put
\[
 H=\max\left(0,\left\lceil-\min_{2\le k\le n}\sum_j w_j l_{kj}\right\rceil\right),
 \qquad U=\frac{2(H+\sum_j w_j u_{1j})}{H+\sum_j w_j}.
\]
Adding $H$ units of mass at zero and normalizing gives a feasible grid
measure with first coefficient at most $U$. The supplied certificates
have $\lambda\le U<0$. The elementary inequalities $\pi<22/7$ and
$\cos x\ge1-x^2/2$ give $0<r_0=1-(22/7)^2/(2(n+2)^2)\le\rho$, so that
$\lambda/r_0\le A\le r_0U$.

\begin{center}
\begin{tabular}{rrrr}\toprule
 Degree $n$ & Grid size $m$ & Lower bound for $A$ & Upper bound for $A$\\
\midrule
 255 & 511 & $-1.4833041887$ & $-1.4830823545$\\
 1023 & 2047 & $-1.4832005976$ & $-1.4831865000$\\
\bottomrule\end{tabular}
\end{center}

The verifier bounds $\pi$ by alternating series in Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$. After reflection into
$[0,\pi]$, it bounds the cosine by its Taylor sums of degrees $32$ and $34$
at a rational argument, allowing for the argument error by
$|\cos u-\cos v|\le|u-v|$. Integer and rational arithmetic suffice.
The search used a floating-point linear program only to propose the weights.

\section*{Supplementary material}
The companion files contain the integer weights for both grids, a Python
standard-library verifier, the optional weight search, and a Lean~4.19.0
proof of the two inequalities establishing $A_8=-1-1/\sqrt5$.
The continuous nonattainment and the grid transfer are proved in the text.

\section*{Author contribution and use of AI}
Mingon Kim, the human author, directed the investigation by asking for the selection and
solution of an open problem and a search for prior work. OpenAI Codex
(GPT-6) selected the endpoint question, developed the analytic and
finite-degree proofs, searched the literature, wrote and ran the Lean and
numerical verification code, and drafted the manuscript.


\begin{thebibliography}{9}
\bibitem{fejer}
L. Fej\'er, \"Uber trigonometrische Polynome, \emph{J. Reine Angew. Math.}
\textbf{146} (1916), 53--82.
\href{https://doi.org/10.1515/crll.1916.146.53}{doi:10.1515/crll.1916.146.53}.
\bibitem{kim}
M. Kim, Finite attainment in R\'ev\'esz's cosine extremal problem,
preprint, 2026. \href{https://hexagonmath.org/2611.01128v1}{Hexagon 2611.01128v1}.
\bibitem{revesz95}
Sz. Gy. R\'ev\'esz, Minimization of maxima of nonnegative and positive
definite cosine polynomials with prescribed first coefficients,
\emph{Acta Sci. Math. (Szeged)} \textbf{60} (1995), 589--608.
\bibitem{revesz07}
Sz. R\'ev\'esz, On some extremal problems of Landau,
\emph{Serdica Math. J.} \textbf{33} (2007), 125--162.
\bibitem{paris}
Sz. Gy. R\'ev\'esz, Problem 22, in \emph{Probl\`emes ouverts:
th\'eorie analytique des polyn\^omes et analyse harmonique},
working group organized by A. Bonami, S. R\'ev\'esz and B. Saffari,
Institut Henri Poincar\'e, Paris, 2007, p.~13.
\href{https://www.renyi.hu/~revesz/OpenProblems.pdf#page=13}{Working group notes}.
\end{thebibliography}
\end{document}